\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counting homomorphisms modulo a prime into affine structures on two and three elements: constant, fixed-point logic with counting, or rank logic},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Hom}{\mathrm{hom}}
\newcommand{\Cinf}{C^{\omega}_{\infty\omega}}
\newcommand{\Ceq}[1]{\equiv_{C^{#1}}}
\newcommand{\FPC}{\mathrm{FPC}}
\newcommand{\FPR}{\mathrm{FPR}}
\newcommand{\Enc}{\mathrm{Enc}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\spn}{\mathrm{span}}
\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\rk}{\mathrm{rk}}

\newcommand{\one}{\mathbf{1}}

\title{Counting homomorphisms modulo a prime into affine structures on two and three elements: constant, fixed-point logic with counting, or rank logic}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
An affine structure over the field $\F_\ell$ is a structure with universe $\F_\ell$ whose relations are cosets of subspaces. For $\ell\in\{2,3\}$, every such structure $H$ and every prime $p$ we determine which logic defines the residue modulo $p$ of the number of homomorphisms from a structure $G$ to $H$. If $H$ has an automorphism of order $p$, the residue is the same for every $G$. Otherwise it is definable in fixed-point logic with counting if every relation of $H$ is the conjunction of its binary projections; if not, it is definable with rank operators over $\F_\ell$ but not in the infinitary counting logic $\Cinf$. For $p=\ell$ this uses a second theorem: for every $k$ there are two encoded systems of linear equations over $\F_\ell$, with at most three variables per equation, that agree on all sentences of $\Cinf$ with $k$ variables, one with exactly one solution and one with none.
\end{abstract}

\section{Introduction}

For finite relational structures $G$ and $H$ of the same signature, $\Hom(G,H)$ denotes the number of homomorphisms from $G$ to $H$. For a fixed $H$ and a prime $p$, computing $\Hom(G,H)$ modulo $p$ is the modular counting constraint satisfaction problem of $H$, studied by Bulatov and Kazeminia for structures on three elements and for conservative structures~\cite{BK25}. This note asks in which logic the residue can be defined. Classes definable in $\FPC$ are decidable in polynomial time without a built-in order, and a class not definable in $\Cinf$ escapes every test that compares structures in $C^k$ for a fixed $k$. The two logics that matter here are fixed-point logic with counting, $\FPC$, and its extension $\FPR_\ell$ by operators for the rank of definable matrices over $\F_\ell$, introduced by Dawar, Grohe, Holm and Laubner~\cite{DGHL09}. Every class of structures definable in $\FPC$ is definable in the infinitary counting logic $\Cinf$, and Atserias, Bulatov and Dawar proved that solvability of systems of linear equations over a nontrivial finite abelian group is not definable in $\Cinf$~\cite[Theorem~4]{ABD09}; it is definable with rank operators when the group is $\F_\ell$~\cite{DGHL09}.

Throughout, $\ell$ is a prime and $\F_\ell=\Z_\ell$ is the field with $\ell$ elements. An \emph{affine structure over $\F_\ell$} is a structure $H$ with universe $\F_\ell$ in which every relation of arity $r$ is a coset $a+W$ of a linear subspace $W\le\F_\ell^r$. A relation $R\subseteq\F_\ell^r$ is \emph{2-decomposable} if it is the conjunction of its binary projections:
\[
R=\{x\in\F_\ell^r:\ (x_i,x_j)\in\{(y_i,y_j):y\in R\}\ \text{for all }1\le i\le j\le r\}.
\]
The \emph{residue of $\Hom(\cdot,H)$ modulo $p$ is definable} in a logic if, for each $r\in\{0,\dots,p-1\}$, the class of structures $G$ with $\Hom(G,H)\equiv r\pmod p$ is definable in that logic. Structures have nonempty universes. $G_0\Ceq{k}G_1$ means that $G_0$ and $G_1$ satisfy the same sentences of $\Cinf$ with at most $k$ variables.

\begin{theorem}\label{thm:main}
Let $\ell\in\{2,3\}$, let $H$ be an affine structure over $\F_\ell$, and let $p$ be a prime.
\begin{enumerate}[(a)]
\item\label{main:upper} The residue of $\Hom(\cdot,H)$ modulo $p$ is definable in $\FPR_\ell$. If every relation of $H$ is 2-decomposable, it is definable in $\FPC$.
\item\label{main:const} If $H$ has an automorphism of order $p$, then either $p=\ell$ and $\Hom(G,H)\equiv0\pmod p$ for every $G$, or $(\ell,p)=(3,2)$ and $\Hom(G,H)\equiv1\pmod 2$ for every $G$.
\item\label{main:lower} If $H$ has no automorphism of order $p$ and some relation of $H$ is not 2-decomposable, then for every $k\ge1$ there are structures $G_0\Ceq{k}G_1$ with $\Hom(G_0,H)\not\equiv\Hom(G_1,H)\pmod p$. So the residue of $\Hom(\cdot,H)$ modulo $p$ is not definable in $\Cinf$, and hence not in $\FPC$.
\end{enumerate}
In particular, if $H$ has no automorphism of order $p$, the residue of $\Hom(\cdot,H)$ modulo $p$ is definable in $\FPC$ if and only if every relation of $H$ is 2-decomposable.
\end{theorem}

\begin{example}\label{ex:moves}
Let $H=(\F_3;\{(x,y,z):x+y+z=0\})$. Every permutation of $\F_3$ is an automorphism of $H$, and the relation is not 2-decomposable (all its binary projections are $\F_3^2$). By \ref{main:const}, $\Hom(G,H)$ is odd for every $G$ and divisible by $3$ for every $G$. For every prime $p\ge5$ there is no automorphism of order $p$, so by \ref{main:upper} and \ref{main:lower} the residue modulo $p$ is definable in $\FPR_3$ and not in $\Cinf$. For $H'=(\F_3;\{(x,y,z):x+y-z=0\})$ the translations are not automorphisms, $H'$ has no automorphism of order $3$, and $\Hom(G,H')\bmod 3$ is $1$ if the homogeneous system with the equation $x_a+x_b-x_c=0$ for each tuple $(a,b,c)$ of $G$ has only the zero solution and $0$ otherwise; by \ref{main:lower} with $p=\ell=3$ this is not definable in $\Cinf$.
\end{example}

\paragraph{Scope.} Theorem~\ref{thm:main} is proved for $\ell\in\{2,3\}$, for single-sorted structures with universe $\F_\ell$ all of whose relations are nonempty cosets of subspaces, and for every prime $p$, including $p=\ell$. The lower bound \ref{main:lower} is against $\Cinf$ and so against $\FPC$; it does not say that the residue is undefinable with rank operators over fields of characteristic other than $\ell$. The theorem does not classify structures that are not affine, structures on more than three elements, or affine structures over $\F_\ell$ with $\ell\ge5$.

\medskip
The case $p=\ell$ of \ref{main:lower} needs pairs of systems of equations in which one system has exactly one solution. Let $E_\ell$ be the structure $E_{G,3}$ of~\cite[Definition~1]{ABD09} for the group $G=\Z_\ell$: its universe is $\Z_\ell$ and, for each $j\in\{1,2,3\}$ and $a\in\Z_\ell$, it has the relation $R^j_a=\{(x_1,\dots,x_j):x_1+\dots+x_j=a\}$. A structure $B$ in the signature of $E_\ell$ is a system of equations with at most three variables per equation, its solutions are the homomorphisms from $B$ to $E_\ell$, and $\Hom(B,E_\ell)$ is their number.

\begin{definition}[3-systems and their encoding]\label{def:enc}
A \emph{3-system} over $\Z_\ell$ consists of a finite set $X$ of variables, a finite set $M$ of \emph{rows}, each row $e$ being a triple $(e_1,e_2,e_3)\in X^3$ in which repetitions are allowed, and a set $D\subseteq X$ of \emph{pinned} variables. With a right-hand side $b:M\to\Z_\ell$ it stands for the equations $x_{e_1}+x_{e_2}+x_{e_3}=b_e$ ($e\in M$) and $x_v=0$ ($v\in D$). We write $A$ for the $M\times X$ matrix over $\Z_\ell$ whose entry at $(e,v)$ is the number of $i\in\{1,2,3\}$ with $e_i=v$, so the equations are $Ax=b$, $x|_D=0$. The structure $\Enc(A,b,D)$ in the signature of $E_\ell$ has universe $X\times\Z_\ell$, whose elements are written $x_{v,i}$, and exactly the following tuples in its relations:
\begin{description}
\item[Rows.] $(x_{e_1,i},x_{e_2,j},x_{e_3,h})\in R^3_{b_e+i+j+h}$ for every $e\in M$ and all $i,j,h\in\Z_\ell$.
\item[Links.] For every $v\in X$ and all $i,j\in\Z_\ell$: $(x_{v,i},x_{v,j})\in R^2_{i+j}$ if $\ell=2$, and $(x_{v,i},x_{v,i},x_{v,j})\in R^3_{j-i}$ if $\ell=3$.
\item[Pins.] $(x_{v,i})\in R^1_{i}$ for every $v\in D$ and $i\in\Z_\ell$.
\end{description}
\end{definition}

The element $x_{v,i}$ stands for $x_v+i$: the links say $y_{v,j}-y_{v,i}=j-i$, so a solution $y$ of $\Enc(A,b,D)$ is determined by $x_v:=y_{v,0}$, and then the row and pin equations say exactly $Ax=b$ and $x|_D=0$. Hence $\Hom(\Enc(A,b,D),E_\ell)$ is the number of solutions of $Ax=b$, $x|_D=0$. For a row $e_0$ let $\one_{e_0}:M\to\Z_\ell$ be $1$ at $e_0$ and $0$ elsewhere.

\begin{theorem}\label{thm:uniq}
Let $\ell\in\{2,3\}$. For every $k\ge1$ there are a 3-system $(X,M,D)$ over $\Z_\ell$ with matrix $A$ and $|D|=\ell-2$, and a row $e_0\in M$, such that for
\[
B_0=\Enc(A,0,D),\qquad B_1=\Enc(A,\one_{e_0},D)
\]
we have $\Hom(B_0,E_\ell)=1$, $\Hom(B_1,E_\ell)=0$ and $B_0\Ceq{k}B_1$. So the class of systems of linear equations over $\Z_\ell$ with at most three variables per equation (structures in the signature of $E_\ell$) that have exactly one solution is not definable in $\Cinf$, and hence not in $\FPC$.
\end{theorem}

\paragraph{Scope.} Theorem~\ref{thm:uniq} is proved for $\ell\in\{2,3\}$ and for the encoding $\Enc$ with $\ell$ copies of each variable. The copies matter: if the two systems are encoded on their variables alone (universe $X$, the triple $e$ in $R^3_{b_e}$), then $R^3_1$ is empty for the right-hand side $0$ and nonempty for $\one_{e_0}$, so the first-order sentence $\exists x\exists y\exists z\,R^3_1(x,y,z)$ separates them. The systems come from a random construction and are not explicit. The theorem does not concern square systems: nonsingularity of a square matrix over a finite field is definable in $\FPC$~\cite[Theorem~35]{BGS02}.

\paragraph{Idea of the proofs.} For affine $H$ the number $\Hom(G,H)$ is $0$ or $\ell^{\,n-\rk}$, where $n$ is the number of elements of $G$ and $\rk$ is the rank of a definable matrix; this gives \ref{main:upper} with rank operators, and for 2-decomposable relations the rank is a count of connected components. For \ref{main:lower}, a relation that is not 2-decomposable defines, by projections and substitutions of constants that never change the number of solutions, a ternary equation with three nonzero coefficients and from it every equation of $E_\ell$; the constants are removed by the standard pinning argument for counting modulo $p$, which needs that $H$ has no automorphism of order $p$. Pairs of systems that $C^k$ cannot tell apart then give pairs of inputs for $H$. For $p\ne\ell$ the pairs of~\cite{ABD09} (solvable against unsolvable) suffice, since a solvable system has a power of $\ell$ many solutions. For $p=\ell$ one count must be $1$ (every other count, $0$ or a positive power of $\ell$, is $0$ modulo $\ell$), and Theorem~\ref{thm:uniq} supplies the counts $1$ and $0$: on a system in which every small set of rows has many variables that fill exactly one of the places of its rows (a boundary expander, Section~\ref{sec:uniq}), every right-hand side is locally consistent (with pinned variables: if consistent on their closure, Lemma~\ref{lem:cons}), so Duplicator wins the bijective pebble game of Section~\ref{sec:prelim} by shifting the copies of each variable, and, for $n$ a multiple of $3$, a uniformly random system of $4n/3$ rows in which every variable fills four of the $4n$ places (a row may repeat a variable) is, with probability tending to $1$, such an expander with kernel $0$ over $\F_2$ and only the constant vectors in its kernel over $\F_3$, which one pinned variable removes.

\paragraph{Credit and priority.} The structures $E_{G,r}$, the copies $x_{v,i}$ and the undefinability of solvability are due to Atserias, Bulatov and Dawar~\cite[Definition~1, Theorem~4]{ABD09}; for decision problems, \cite[Corollary~16]{ABD09} shows that definability of $\mathrm{CSP}(B)$ in $\Cinf$ forces the variety generated by the algebra of $B$ to omit the unary and affine types. Over $\F_2$ and without pins, Lemmas~\ref{lem:enc} and~\ref{lem:cons} play the roles of Lemmas~2 and~5 of Atserias and Dawar~\cite{AD19}, who pair a system with its homogeneous companion and obtain local consistency from resolution width; Lemma~\ref{lem:cons} obtains it from boundary expansion by a closure argument. The pinning step is Proposition~2.2(2) of~\cite{BK25}, proved by Kazeminia and Bulatov~\cite{KB25}, and the orbit argument in the proof of \ref{main:const} is the one behind their reduction to structures without automorphisms of order $p$~\cite[Proposition~2.1]{BK25}; Lemma~\ref{lem:pin} proves the form used here, arranged to keep track of $\Ceq{k}$. Peng and Wu~\cite{PW26}, in an unrefereed preprint, state a criterion for definability of the exact number of homomorphisms with rank operators over prescribed prime fields. To our knowledge, Theorems~\ref{thm:main} and~\ref{thm:uniq} have not been stated before.

\section{Preliminaries}\label{sec:prelim}

\paragraph{Structures and logics.} A signature is a finite set of relation symbols, each with an arity $r\ge1$; structures are finite, with nonempty universe. A homomorphism from $G$ to $H$ is a map $\varphi$ of universes such that $(\varphi(t_1),\dots,\varphi(t_r))\in R^H$ for every symbol $R$ and every $(t_1,\dots,t_r)\in R^G$. $\Aut(H)$ and $\End(H)$ are the sets of automorphisms and of endomorphisms (homomorphisms from $H$ to $H$) of $H$.

The logic $C_{\infty\omega}$ extends first-order logic by counting quantifiers $\exists^{\ge i}x$ and by conjunctions and disjunctions of arbitrary sets of formulas; $C^k$ is its fragment with at most $k$ distinct variables, and $\Cinf=\bigcup_kC^k$. If a class $\mathcal K$ of structures is definable by a sentence of $C^k$ and $G_0\Ceq{k}G_1$, then $G_0\in\mathcal K$ if and only if $G_1\in\mathcal K$. Every formula of fixed-point logic with counting, $\FPC$, is equivalent to one of $\Cinf$~\cite[Section~2]{ABD09}. $\FPR_\ell$ is $\FPC$ extended by the operators $\mathrm{rk}_\ell$ of~\cite{DGHL09}, which give, as a number term, the rank over $\F_\ell$ of a matrix whose rows and columns are indexed by tuples of elements and whose entries are given by number terms, read modulo $\ell$. We use two standard facts about $\FPC$: it defines reachability in definable graphs and the number of equivalence classes, of each size, of a definable equivalence relation; and every polynomial-time computable function of numbers at most polynomial in the size of the structure is definable on its number sort (the Immerman--Vardi theorem on the ordered number sort).

The \emph{bijective $k$-pebble game} on $G_0$ and $G_1$~\cite[Section~2]{ABD09} has pebble pairs $1,\dots,k$; a position is a partial map from pebble pairs to pairs $(g_0,g_1)$ of elements, and it is a \emph{partial isomorphism} if the relation $\{(g_0,g_1)\}$ it describes is an injective partial map that preserves all relations in both directions. In each move Spoiler chooses a pebble pair $i$, Duplicator answers with a bijection $f$ from $G_0$ to $G_1$ such that $f(g_0)=g_1$ for every other pebble pair $(g_0,g_1)$ on the board (if no bijection exists, Spoiler wins), and Spoiler picks $g\in G_0$ and puts pebble pair $i$ on $(g,f(g))$. Spoiler wins if a position is not a partial isomorphism. By Hella's theorem~\cite{Hel96} (see~\cite[Section~2]{ABD09}), $G_0\Ceq{k}G_1$ if and only if Duplicator has a strategy to play forever. We call a position \emph{safe} if Duplicator has such a strategy from it; a safe position is a partial isomorphism. (A pebble pair is a pair of tokens, one on each structure, that are placed and removed together.)

\begin{theorem}[{Atserias, Bulatov and Dawar~\cite[Section~3, proof of Theorem~4]{ABD09}}]\label{thm:abd}
Let $\ell$ be a prime. For every $k\ge1$ there are structures $A_0\Ceq{k}A_1$ in the signature of $E_\ell$ such that $A_0$ has a homomorphism to $E_\ell$ and $A_1$ has none.
\end{theorem}

\paragraph{Codes.} For a field $F$, a \emph{code} is a linear subspace $C\le F^r$; its elements are \emph{words}, the \emph{weight} of a word is the number of its nonzero entries, and $\spn_2(C)$ is the span of the words of $C$ of weight at most $2$. \emph{Shortening} $C$ at coordinate $i$ gives the code $\{v|_{-i}:v\in C,\ v_i=0\}\le F^{r-1}$ and \emph{puncturing} at $i$ gives $\{v|_{-i}:v\in C\}$, where $v|_{-i}$ deletes entry $i$. For a coset $R=a+W\subseteq F^r$ its \emph{dual code} is $W^\perp=\{v\in F^r:\sum_iv_iw_i=0\text{ for all }w\in W\}$.

\begin{lemma}\label{lem:dec}
A coset $R=a+W\subseteq\F_\ell^r$ is 2-decomposable if and only if $W^\perp=\spn_2(W^\perp)$.
\end{lemma}
\begin{proof}
For $i\le j$ let $P_{ij}=\{(w_i,w_j):w\in W\}$ and $W_{ij}=\{w\in\F_\ell^r:(w_i,w_j)\in P_{ij}\}$. The right-hand side of the definition of 2-decomposability is $a+\bigcap_{i\le j}W_{ij}$, so $R$ is 2-decomposable if and only if $W=\bigcap_{i\le j}W_{ij}$, that is, if and only if $W^\perp=\sum_{i\le j}W_{ij}^\perp$. A word $v$ lies in $W_{ij}^\perp$ if and only if it is supported on $\{i,j\}$ and $v_iw_i+v_jw_j=0$ for all $w\in W$ (for $i=j$: $v_iw_i=0$), that is, if and only if $v\in W^\perp$ and $v$ is supported on $\{i,j\}$. So $\sum_{i\le j}W_{ij}^\perp=\spn_2(W^\perp)$.
\end{proof}

\section{Upper bounds and the constant case}\label{sec:upper}

Let $H$ be an affine structure over $\F_\ell$, $\ell$ a prime. For each relation symbol $R$ of arity $r$ fix a matrix $C_R$ with $r$ columns and a vector $d_R$ over $\F_\ell$ with $R^H=\{x:C_Rx=d_R\}$. For a structure $G$ with $n$ elements let $\Sigma_G$ be the system in the unknowns $\varphi(g)$, $g\in G$, with the equations $\sum_j(C_R)_{ij}\,\varphi(t_j)=(d_R)_i$ for every $R$, every $t\in R^G$ and every row index $i$ of $C_R$; let $M_G$ be its coefficient matrix and $d_G$ its right-hand side.

\begin{lemma}\label{lem:count}
$\Hom(G,H)=\ell^{\,n-\rk M_G}$ if $\rk M_G=\rk(M_G\,|\,d_G)$, and $\Hom(G,H)=0$ otherwise.
\end{lemma}
\begin{proof}
The homomorphisms from $G$ to $H$ are the solutions of $\Sigma_G$. A system over $\F_\ell$ is solvable if and only if the two ranks agree, and then its solution set is a coset of the kernel of $M_G$, which has $\ell^{\,n-\rk M_G}$ elements.
\end{proof}

\begin{lemma}\label{lem:bin}
Let $\ell$ be a prime and let $H$ be an affine structure over $\F_\ell$ all of whose relations are 2-decomposable. There are an $\FPC$-sentence $\zeta$ and an $\FPC$ number term $\nu$ such that $\Hom(G,H)=\ell^{\,\nu(G)}$ if $G\models\zeta$ and $\Hom(G,H)=0$ otherwise.
\end{lemma}

The proof is in Appendix~\ref{app:bin}.

\begin{proof}[Proof of Theorem~\ref{thm:main}\ref{main:upper}]
By Lemma~\ref{lem:count}, the residue of $\Hom(G,H)$ modulo $p$ is a polynomial-time computable function of the three numbers $n$, $\rk M_G$ and $\rk(M_G\,|\,d_G)$, each at most polynomial in $n$. The matrices $M_G$ and $(M_G\,|\,d_G)$ have rows indexed by a tuple $t$ of elements together with one of finitely many labels $(R,i)$ and columns indexed by elements (and one further column), and each entry is one of finitely many constants, selected by quantifier-free formulas about the equality type of the row and column indices (in column $g$, the sum of $(C_R)_{ij}$ over the $j$ with $t_j=g$), and so is given by a number term; for $|G|\ge2$, encoding the labels by equality types of tuples of elements, both ranks are number terms of $\FPR_\ell$, and the finitely many one-element structures, each with a fixed residue, are added by a case distinction on first-order sentences. This gives the first claim. The second follows in the same way from Lemma~\ref{lem:bin}: the residue of $\ell^{\,\nu(G)}$ modulo $p$ is a polynomial-time computable function of $\nu(G)\le n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\ref{main:const}]
Let $\alpha$ be an automorphism of $H$ of order $p$. A permutation of $\ell\le3$ points of prime order $p$ exists only for $p\le\ell$, so $p=\ell$ or $(\ell,p)=(3,2)$. The group generated by $\alpha$ acts on the set of homomorphisms from $G$ to $H$ by $\varphi\mapsto\alpha\circ\varphi$; its orbits have size dividing $p$, hence $1$ or $p$, so $\Hom(G,H)$ is congruent modulo $p$ to the number of $\varphi$ with $\alpha\circ\varphi=\varphi$, that is, of homomorphisms whose values are fixed points of $\alpha$.

If $p=\ell$, then $\alpha$ is a cycle through all $\ell$ points and has no fixed point; as $G$ is nonempty, no such $\varphi$ exists and $\Hom(G,H)\equiv0\pmod p$.

If $(\ell,p)=(3,2)$, then $\alpha$ is a transposition, so $\alpha(x)=-x+c$ for some $c\in\F_3$ (the three maps $x\mapsto-x+c$ are the three transpositions of $\F_3$), with the single fixed point $h=-c$. The only candidate is the constant map $\varphi_h$ with value $h$. Let $R=a+W$ be a relation of $H$ and $y\in R$. Then $\alpha(y)=-y+c\one\in R$, where $\one$ is the all-ones tuple. A coset $a+W$ contains $\lambda y+\lambda'y'$ whenever it contains $y,y'$ and $\lambda+\lambda'=1$, and $2+2=1$ in $\F_3$; so $2y+2\alpha(y)=2c\one=h\one$ lies in $R$. Thus $(h,\dots,h)$ lies in every relation of $H$, $\varphi_h$ is a homomorphism, and $\Hom(G,H)\equiv1\pmod2$.
\end{proof}

\section{From a relation that is not 2-decomposable to linear equations}\label{sec:define}

\begin{lemma}\label{lem:codes}
Let $F$ be a field and let $C\le F^r$ be a code with $C\ne\spn_2(C)$. Then a sequence of shortenings and puncturings turns $C$ into a code in $F^3$ spanned by one word of weight $3$.
\end{lemma}

The proof is in Appendix~\ref{app:codes}.

\begin{definition}\label{def:strict}
Let $H$ be a structure with universe $\F_\ell$ and let $\rho\subseteq\F_\ell^j$. A \emph{strict definition} of $\rho$ over $H$ is a finite set $\Phi$ of atoms $R(s_1,\dots,s_r)$, where $R$ is a relation symbol of $H$ and each $s_i$ is one of the variables $x_1,\dots,x_j$, an element of a finite set $Z$ of \emph{witness variables}, or a constant $c\in\F_\ell$, such that for every $a\in\F_\ell^j$ the number of maps $Z\to\F_\ell$ that, together with $x_i\mapsto a_i$, make every atom of $\Phi$ true in $H$ is $1$ if $a\in\rho$ and $0$ if $a\notin\rho$.
\end{definition}

For example, if $S=\{(x,y,z):x+y+z=\delta\}$, the single atom $S(x_1,x_2,c)$ with the constant $c=\delta-e$ and no witness variables is a strict definition of $\{(x_1,x_2):x_1+x_2=e\}$ over $(\F_\ell;S)$.

Strict definitions compose: if $\rho$ has a strict definition over the expansion of $H$ by relations $\rho_1,\dots,\rho_q$, and each $\rho_i$ has one over $H$, then replacing each atom $\rho_i(\bar s)$ by a copy of the definition of $\rho_i$ with fresh witness variables gives a strict definition of $\rho$ over $H$, because the numbers of witnesses multiply.

\begin{lemma}\label{lem:ternary}
Let $\ell$ be a prime and let $R=a+W\subseteq\F_\ell^r$ be a coset that is not 2-decomposable. Then some relation $S=\{(x,y,z)\in\F_\ell^3:\lambda_1x+\lambda_2y+\lambda_3z=\delta\}$ with $\lambda_1,\lambda_2,\lambda_3\ne0$ has a strict definition over $(\F_\ell;R)$.
\end{lemma}

The proof is in Appendix~\ref{app:codes}.

\begin{lemma}\label{lem:edef}
Let $\ell\in\{2,3\}$ and $S=\{(x,y,z)\in\F_\ell^3:\lambda_1x+\lambda_2y+\lambda_3z=\delta\}$ with $\lambda_1,\lambda_2,\lambda_3\ne0$. Every relation $R^j_a$ of $E_\ell$ ($1\le j\le3$, $a\in\Z_\ell$) has a strict definition over $(\F_\ell;S)$.
\end{lemma}
\begin{proof}
The nonzero elements of $\F_\ell$ are $\pm1$. Multiplying the equation by $-1$ if at least two of the $\lambda_i$ are $-1$, and then permuting the three coordinates of $S$, changes neither the hypothesis nor the conclusion; so we may assume that $S$ is $x+y+z=\delta$ (case~1) or $x+y-z=\delta$ (case~2; for $\ell=2$ the two cases coincide). In both cases the atom $S(x,y,\cdot)$ with a suitable constant in the third place defines $N_e=\{(x,y):x+y=e\}$ for every $e$: the constant is $\delta-e$ in case~1 and $e-\delta$ in case~2. So $R^2_a=N_a$ and $R^1_a$, by the atom $N_a(x,0)$, are strictly defined. For $R^3_a$:

Case 1. $\{S(x,y,w),\ N_0(z,v),\ N_{\delta-a}(v,w)\}$ with witness variables $w,v$: the atoms force $w=\delta-x-y$, $v=-z$ and $w=\delta-a-v=\delta-a+z$, so they have exactly one solution in $(w,v)$ if $x+y+z=a$ and none otherwise.

Case 2. $\{S(x,y,w),\ N_{a-\delta}(w,z)\}$ with the witness variable $w$: the atoms force $w=x+y-\delta$ and $w+z=a-\delta$, so they have exactly one solution in $w$ if $x+y+z=a$ and none otherwise.
\end{proof}

\begin{proposition}\label{prop:strict}
Let $\ell\in\{2,3\}$ and let $H$ be an affine structure over $\F_\ell$ with a relation that is not 2-decomposable. Then every relation $R^j_a$ of $E_\ell$ has a strict definition $\Phi^j_a$ over $H$.
\end{proposition}
\begin{proof}
Compose the strict definitions of Lemmas~\ref{lem:ternary} and~\ref{lem:edef}.
\end{proof}

\section{Transfer to \texorpdfstring{$H$}{H}: gadgets and pinning}\label{sec:transfer}

\begin{definition}\label{def:gadget}
Let $\sigma,\tau$ be signatures. A \emph{gadget construction} $\Gamma$ from $\sigma$ to $\tau$ consists of a finite set $U$, a finite set $\Gamma_\emptyset$ of $\tau$-atoms with entries in $U$, and for each $\rho\in\sigma$ of arity $j$ a finite set $Z_\rho$ and a finite set $\Gamma_\rho$ of $\tau$-atoms with entries in $\{x_1,\dots,x_j\}\cup Z_\rho\cup U$. For a $\sigma$-structure $A$, the $\tau$-structure $\Gamma(A)$ has universe
\[
A\ \sqcup\ U\ \sqcup\ \{(\rho,t,z):\rho\in\sigma,\ t\in\rho^A,\ z\in Z_\rho\},
\]
and its relations consist of the atoms of $\Gamma_\emptyset$ and, for every $\rho\in\sigma$, every $t\in\rho^A$ and every atom of $\Gamma_\rho$, the tuple obtained from that atom by replacing $x_i$ by $t_i$ and $z\in Z_\rho$ by $(\rho,t,z)$. The elements $(\rho,t,z)$ are called \emph{witnesses over $t$}.
\end{definition}

\begin{lemma}\label{lem:gadget}
Let $\Gamma$ be a gadget construction from $\sigma$ to $\tau$, let $q\ge1$ be at least the largest arity in $\sigma$, and let $k\ge1$. If $A_0\Ceq{q(k+1)}A_1$, then $\Gamma(A_0)\Ceq{k}\Gamma(A_1)$.
\end{lemma}

The proof is in Appendix~\ref{app:gadget}.

Now fix $\ell\in\{2,3\}$, an affine structure $H$ over $\F_\ell$ with a relation that is not 2-decomposable, and the strict definitions $\Phi^j_a$ of Proposition~\ref{prop:strict}. For a partition $\theta$ of the set $\F_\ell$ write $[c]$ for the block of $c$. Let $\Gamma_\theta$ be the gadget construction from the signature of $E_\ell$ to that of $H$ with $U$ the set of blocks of $\theta$; with $\Gamma_\emptyset$ consisting of the atoms $R([a_1],\dots,[a_r])$ for every symbol $R$ and every $(a_1,\dots,a_r)\in R^H$; and, for $\rho=R^j_a$, with $Z_\rho$ the witness variables of $\Phi^j_a$ and $\Gamma_\rho$ the atoms of $\Phi^j_a$ in which every constant $c$ is replaced by $[c]$. Write $\theta\le\pi$ if the partition $\theta$ refines $\pi$. For a partition $\theta$ of $\F_\ell$ let $\mu(\theta)=1$ if all blocks are singletons, $\mu(\theta)=-1$ if $\theta$ has exactly one block of size $2$ and no larger block, and $\mu(\theta)=2$ if $\ell=3$ and $\theta$ has the single block $\F_3$. Then for every partition $\pi$ of $\F_\ell$
\begin{equation}\label{eq:mobius}
\sum_{\theta\le\pi}\mu(\theta)=\begin{cases}1&\text{if all blocks of }\pi\text{ are singletons,}\\0&\text{otherwise:}\end{cases}
\end{equation}
the sums are $1$; $1-1$ for one block of size $2$; and, for the single block $\F_3$, which is refined by all five partitions of $\F_3$ (the partition into singletons with $\mu=1$, the three partitions with one block of size $2$ with $\mu=-1$ each, and $\{\F_3\}$ with $\mu=2$), $1-3+2=0$. (These are the values of the M\"obius function of the lattice of partitions.)

For example, for $\ell=2$ the constants $0,1$ become two elements $[0]\ne[1]$ of $\Gamma_\theta(A)$ if $\theta$ has two blocks, and one element if $\theta=\{\F_2\}$; Lemma~\ref{lem:pin} combines the counts so that only automorphisms of $H$ remain.

\begin{lemma}\label{lem:pin}
For every structure $A$ in the signature of $E_\ell$,
\[
\sum_{\theta}\mu(\theta)\,\Hom(\Gamma_\theta(A),H)=|\Aut(H)|\cdot\Hom(A,E_\ell),
\]
the sum over all partitions $\theta$ of $\F_\ell$.
\end{lemma}
\begin{proof}
For a map $\epsilon:\F_\ell\to\F_\ell$ let $N(\epsilon)$ be the number of maps $\psi$ from $A$ and the witnesses to $\F_\ell$ such that, for every $\rho=R^j_a$ and $t\in\rho^A$, every atom of $\Phi^j_a$ is true in $H$ when $x_i$ is read as $\psi(t_i)$, $z$ as $\psi(\rho,t,z)$ and each constant $c$ as $\epsilon(c)$. A homomorphism from $\Gamma_\theta(A)$ to $H$ restricts on $U$ to a map $[c]\mapsto\epsilon(c)$, where $\epsilon:\F_\ell\to\F_\ell$ is constant on the blocks of $\theta$ and, by the atoms of $\Gamma_\emptyset$, an endomorphism of $H$; the rest of the homomorphism is a map $\psi$ counted by $N(\epsilon)$, and every such pair $(\epsilon,\psi)$ is a homomorphism. With $\ker\epsilon$ the partition of $\F_\ell$ into the nonempty fibers of $\epsilon$,
\[
\Hom(\Gamma_\theta(A),H)=\sum_{\epsilon\in\End(H),\ \theta\le\ker\epsilon}N(\epsilon),
\]
and so, by (\ref{eq:mobius}),
\[
\sum_\theta\mu(\theta)\,\Hom(\Gamma_\theta(A),H)=\sum_{\epsilon\in\End(H)}N(\epsilon)\sum_{\theta\le\ker\epsilon}\mu(\theta)=\sum_{\epsilon\in\End(H)\text{ injective}}N(\epsilon).
\]
An injective endomorphism of the finite structure $H$ is an automorphism, and for $\epsilon\in\Aut(H)$ the map $\psi\mapsto\epsilon^{-1}\circ\psi$ is a bijection between the maps counted by $N(\epsilon)$ and those counted by $N(\mathrm{id})$. Finally $N(\mathrm{id})=\Hom(A,E_\ell)$: by strictness of the $\Phi^j_a$, a map $A\to\F_\ell$ extends to a map counted by $N(\mathrm{id})$ in exactly one way if it is a homomorphism to $E_\ell$ and in no way otherwise.
\end{proof}

\begin{proposition}\label{prop:transfer}
Let $\ell\in\{2,3\}$, let $H$ be an affine structure over $\F_\ell$ with a relation that is not 2-decomposable, and let $p$ be a prime such that $H$ has no automorphism of order $p$. Let $k\ge1$ and let $A_0\Ceq{3k+3}A_1$ be structures in the signature of $E_\ell$ with $\Hom(A_0,E_\ell)\not\equiv\Hom(A_1,E_\ell)\pmod p$. Then for some partition $\theta$ of $\F_\ell$ the structures $G_0=\Gamma_\theta(A_0)$ and $G_1=\Gamma_\theta(A_1)$ satisfy $G_0\Ceq{k}G_1$ and $\Hom(G_0,H)\not\equiv\Hom(G_1,H)\pmod p$.
\end{proposition}
\begin{proof}
By Cauchy's theorem $p$ does not divide $|\Aut(H)|$. If $\Hom(\Gamma_\theta(A_0),H)\equiv\Hom(\Gamma_\theta(A_1),H)\pmod p$ for every $\theta$, Lemma~\ref{lem:pin} gives $|\Aut(H)|\,(\Hom(A_0,E_\ell)-\Hom(A_1,E_\ell))\equiv0\pmod p$, a contradiction. So the residues differ for some $\theta$, and $G_0\Ceq{k}G_1$ by Lemma~\ref{lem:gadget} with $q=3$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\ref{main:lower}, given Theorem~\ref{thm:uniq}]
Let $k\ge1$. Theorem~\ref{thm:uniq}, applied with $3k+3$ in place of $k$, gives structures $B_0\Ceq{3k+3}B_1$ in the signature of $E_\ell$ with $\Hom(B_0,E_\ell)=1$ and $\Hom(B_1,E_\ell)=0$. These numbers differ modulo every prime, so Proposition~\ref{prop:transfer} gives $G_0\Ceq{k}G_1$ with different residues of $\Hom(\cdot,H)$ modulo $p$. If the residue were definable in $\Cinf$, the $p$ defining sentences would all lie in $C^{k}$ for one $k$, and the pair for this $k$ would have equal residues, a contradiction.

For $p\ne\ell$ one can use the pairs of Theorem~\ref{thm:abd} instead, which makes this case independent of Theorem~\ref{thm:uniq}. Let $A_0\Ceq{3k+3}A_1$ be such a pair. By Lemma~\ref{lem:count}, applied to the affine structure $E_\ell$, the number $\Hom(A_0,E_\ell)$ is a power of $\ell$ and so is not divisible by $p$, while $\Hom(A_1,E_\ell)=0$.
\end{proof}

The last sentence of Theorem~\ref{thm:main} follows from \ref{main:upper} and \ref{main:lower}.

\section{Systems with exactly one solution}\label{sec:uniq}

Let $(X,M,D)$ be a 3-system over $\Z_\ell$ with matrix $A$ (Definition~\ref{def:enc}). Row $e$ has three \emph{sockets} $(e,1),(e,2),(e,3)$, and the variable $e_i$ \emph{occupies} socket $(e,i)$. For $S\subseteq M$ the \emph{boundary} $\partial S$ is the set of variables that occupy exactly one socket of the rows in $S$. For reals $r\ge1$ and $\gamma>0$ the system is an \emph{$(r,\gamma)$-boundary expander} if $|\partial S|\ge\gamma|S|$ for every $S\subseteq M$ with $1\le|S|\le r$. Plan: Lemma~\ref{lem:enc} turns suitable families of partial assignments into a strategy for Duplicator, Lemma~\ref{lem:cons} builds them on boundary expanders, and Lemma~\ref{lem:rand} gives expanders with the required kernel. For a partial map $s:P\to\Z_\ell$, $P\subseteq X$, and a row $e$ with $e_1,e_2,e_3\in P$ write $(As)_e=s(e_1)+s(e_2)+s(e_3)$.

\begin{lemma}\label{lem:enc}
Let $\ell\in\{2,3\}$, let $(X,M,D)$ be a 3-system over $\Z_\ell$, let $b,b':M\to\Z_\ell$, $d=b-b'$, and $k\ge1$. Suppose $\mathcal F$ is a nonempty set of partial maps $s:P\to\Z_\ell$ with $P\subseteq X$, $|P|\le k$, that is closed under restrictions and such that
\begin{enumerate}[(i)]
\item for every $s\in\mathcal F$ with domain $P$: $(As)_e=d_e$ for every row $e$ with $e_1,e_2,e_3\in P$, and $s(v)=0$ for every $v\in P\cap D$;
\item for every $s\in\mathcal F$ with domain of size less than $k$ and every $v\in X$ there is $s'\in\mathcal F$ that extends $s$ and is defined at $v$.
\end{enumerate}
Then $\Enc(A,b,D)\Ceq{k}\Enc(A,b',D)$.
\end{lemma}

The proof is in Appendix~\ref{app:game}.

\begin{lemma}\label{lem:cons}
Let $\ell\ge2$ be an integer and let $(X,M,D)$ be a 3-system over $\Z_\ell$ that is an $(r,\gamma)$-boundary expander with $r\ge2$, and let $k\ge1$ with $k+|D|\le\gamma r/2$. For $J\subseteq X$ call $S\subseteq M$ \emph{$J$-sealed} if $|S|\le r/2$ and $\partial S\subseteq J$, and let $\Cl(J)$ be the union of all $J$-sealed sets. (In a $J$-sealed set every variable outside $J$ occupies none or at least two of its sockets.) Let $d:M\to\Z_\ell$ be such that some $\tau_0:X\to\Z_\ell$ with $\tau_0|_D=0$ satisfies $(A\tau_0)_e=d_e$ for every $e\in\Cl(D)$. Then the set $\mathcal F$ of all $s:P\to\Z_\ell$ with $P\subseteq X$, $|P|\le k$, for which some $\tau:X\to\Z_\ell$ extends $s$, vanishes on $D$ and satisfies $(A\tau)_e=d_e$ for every $e\in\Cl(P\cup D)$, is nonempty, is closed under restrictions and satisfies conditions (i) and (ii) of Lemma~\ref{lem:enc} (which make sense for every $\ell$).
\end{lemma}

The proof is in Appendix~\ref{app:game}.

\begin{lemma}\label{lem:rand}
Let $n$ be a multiple of $3$, $m=4n/3$, $X=\{1,\dots,n\}$, $M=\{1,\dots,m\}$, and let $\beta$ be a uniformly random bijection from $M\times\{1,2,3\}$ to $X\times\{1,2,3,4\}$. Let $A_n$ be the matrix of the 3-system in which $e_i$ is the first entry of $\beta(e,i)$. With probability tending to $1$ as $n\to\infty$:
\begin{enumerate}[(a)]
\item the system is an $(\varepsilon n,\tfrac12)$-boundary expander, where $\varepsilon=2\cdot10^{-8}$;
\item the kernel of $A_n$ over $\F_2$ is $0$, and the kernel of $A_n$ over $\F_3$ is $\spn(\one)$, where $\one$ is the all-ones vector.
\end{enumerate}
\end{lemma}

The proof is in Appendix~\ref{app:rand}. Part (a) is proved by hand; part (b) uses the computation described in the section Computations (after Section~7).

\begin{proof}[Proof of Theorem~\ref{thm:uniq}]
Fix $k$ and $\ell\in\{2,3\}$. By Lemma~\ref{lem:rand} there are a multiple $n$ of $3$ with $\varepsilon n/4\ge k+1$ and a 3-system with matrix $A=A_n$ that satisfies (a) and (b) for $\F_\ell$. Put $r=\varepsilon n\ge8$ and $\gamma=\frac12$. Let $D=\emptyset$ if $\ell=2$ and $D=\{v_0\}$ for one variable $v_0$ if $\ell=3$. By (b), the system $Ax=0$, $x|_D=0$ has exactly one solution, $x=0$: over $\F_3$ the kernel consists of the constant vectors, and the pin leaves only $0$.

As $m>n\ge\rk A$, there is $y:M\to\F_\ell$, $y\ne0$, with $y^{\mathsf T}A=0$. Let $S$ be its support. If a variable $v$ occupied exactly one socket of the rows in $S$, in row $e$, the entry of $y^{\mathsf T}A$ at $v$ would be $y_e\ne0$; so $\partial S=\emptyset$, and by (a) $|S|>\varepsilon n\ge8$. By step (2) of the proof of Lemma~\ref{lem:cons} (applicable as $|D|\le\gamma r/2$), $|\Cl(D)|\le2|D|\le2$. So there is a row $e_0\in S\setminus\Cl(D)$. Since $y^{\mathsf T}\one_{e_0}=y_{e_0}\ne0$ and $y^{\mathsf T}Ax=0$ for every $x$, the system $Ax=\one_{e_0}$ has no solution. Hence $B_0=\Enc(A,0,D)$ has exactly one solution and $B_1=\Enc(A,\one_{e_0},D)$ none.

Apply Lemma~\ref{lem:cons} with $d=0-\one_{e_0}$ and $\tau_0=0$: $d$ vanishes on $\Cl(D)$ because $e_0\notin\Cl(D)$, and $k+|D|\le k+1\le\varepsilon n/4=\gamma r/2$. Lemma~\ref{lem:enc} with $b=0$, $b'=\one_{e_0}$ gives $B_0\Ceq{k}B_1$.
\end{proof}

\section{Open questions}

\begin{question}
Does Theorem~\ref{thm:main} hold for affine structures over $\F_\ell$ for primes $\ell\ge5$? Lemmas~\ref{lem:count}, \ref{lem:bin}, \ref{lem:codes}, \ref{lem:ternary}, \ref{lem:gadget} and~\ref{lem:cons} are proved for every prime $\ell$; the proofs here use $\ell\le3$ in Lemma~\ref{lem:edef} (the nonzero coefficients are $\pm1$), in Lemma~\ref{lem:rand}(b), in Theorem~\ref{thm:main}\ref{main:const}, in the links of Definition~\ref{def:enc} and Lemma~\ref{lem:enc}, and in the values of $\mu$ in (\ref{eq:mobius}), which the M\"obius function of the lattice of partitions of $\F_\ell$ would replace.
\end{question}

\begin{question}
For $\ell\in\{2,3\}$ and a prime $q\ne\ell$, is the class of systems over $\F_\ell$ with exactly one solution, encoded as in Theorem~\ref{thm:uniq}, definable in fixed-point logic with rank operators over $\F_q$?
\end{question}

\section*{Computations}

Lemma~\ref{lem:rand}(b) rests on one computation: the bounds $g_2\le-5\cdot10^{-3}$ and $g_3\le-4\cdot10^{-4}$ of Appendix~\ref{app:rand} on the stated regions, for suitable parameters. A program covers the interval of (\ref{eq:g2}) by $5$ cells and the region of (\ref{eq:g3}) by $31$ cells with rational vertices, fixes rational parameters for each cell, and evaluates the functions at the vertices of each cell in ball arithmetic (Arb through python-flint~0.9.0, 160 bits; Python~3); a cell is accepted only if the upper end of every enclosure is below $-10^{-5}$. The largest certified upper bounds over all cells are $-0.005353$ for $g_2$ and $-0.000401$ for $g_3$, rounded up; these give the bounds $-5\cdot10^{-3}$ and $-4\cdot10^{-4}$ used in Appendix~\ref{app:rand}. The cells and parameters are written to a certificate, and a second mode of the program re-evaluates every line from the certificate alone and checks, in exact rational arithmetic, that the cells cover the two regions. Each run takes under ten seconds. The program, the certificate and both outputs are in the folder of computations of the archived source of this note, also deposited at \url{https://doi.org/10.5281/zenodo.25610664}; its README gives the two commands. No other statement of this note uses a computer.

\section*{Status}

Version~1, December 2026. No formal (Lean) proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the theorems; Claude Fable 5.2 wrote this note, put the proofs of Section~\ref{sec:transfer} in their present form and wrote the program of the section Computations; separate Claude Opus 5.5 and Claude Sonnet 5.5 instances checked the statements and proofs, recomputed the numerical bounds and read the note for privacy. A Google Gemini model read a draft as a referee and found a missing case in one proof, now added. These checks are not peer review.

\appendix

\section{Proof of the lemma on random systems}\label{app:rand}

This appendix proves Lemma~\ref{lem:rand}. We use $(N/j)^j\le\binom{N}{j}\le(eN/j)^j$ for $1\le j\le N$, $\binom{a}{j}/\binom{N}{j}\le(a/N)^j$ for $j\le a\le N$, and $e^{NH(j/N)}/(N+1)\le\binom Nj\le e^{NH(j/N)}$, where $H(x)=-x\ln x-(1-x)\ln(1-x)$ and $0\ln0=0$. Under $\beta$, the set of variable sockets (elements of $X\times\{1,2,3,4\}$) matched to a fixed set of $j$ row sockets is a uniformly random $j$-subset of the $4n$ variable sockets, and conversely.

\paragraph{Part (a).} Let $S\subseteq M$ with $|S|=s$, $1\le s\le\varepsilon n$, and $|\partial S|<s/2$, and let $N$ be the number of variables that occupy at least one socket of the rows in $S$. Counting the $3s$ sockets, $3s\ge|\partial S|+2(N-|\partial S|)$, so $N\le(3s+|\partial S|)/2<7s/4$, and $N\le t:=\lceil7s/4\rceil-1$. Here $1\le t<n$ and $3s\le4t$. So the $3s$ sockets of $S$ are matched into the $4t$ sockets of some set of $t$ variables. By the union bound over $S$ and this set, the probability that some $S$ of size $s$ has $|\partial S|<s/2$ is at most
\[
\binom ms\binom nt\Bigl(\frac tn\Bigr)^{3s}\le\Bigl(\frac{4en}{3s}\Bigr)^{s}e^{t}\Bigl(\frac tn\Bigr)^{3s-t}\le\Bigl(\frac{4en}{3s}\Bigr)^{s}e^{7s/4}\Bigl(\frac{7s}{4n}\Bigr)^{5s/4}=\Bigl(\kappa\,(s/n)^{1/4}\Bigr)^{s},
\]
with $\kappa=\frac43e^{11/4}(\frac74)^{5/4}$; we used $t<7s/4$, $t/n<1$ and $3s-t>5s/4$. From $e^{11/4}<15.65$ and $(7/4)^{5/4}<2.013$ we get $\kappa<42.01$, and $84.02^4<5\cdot10^7$, so $(2\kappa)^{-4}>2\cdot10^{-8}=\varepsilon$ and $\kappa(s/n)^{1/4}\le\frac12$ for $s\le\varepsilon n$. Hence the probability that the system is not an $(\varepsilon n,\frac12)$-boundary expander is at most
\[
\sum_{1\le s\le\sqrt n}\bigl(\kappa n^{-1/8}\bigr)^s+\sum_{s>\sqrt n}2^{-s}\ \longrightarrow\ 0\qquad(n\to\infty).
\]

\paragraph{Part (b), small supports.} Let $x:X\to\F_\ell$ have support $Y$ of size $w\ge1$. If $A_nx=0$, no row has exactly one socket occupied by a variable of $Y$ (the row sum would be a single nonzero value). Then the $4w$ sockets of the variables of $Y$ are matched into at most $2w$ rows. Let $w\le n/2$, so that $2w\le m$; then they are matched into the $6w$ sockets of some set of $2w$ rows. Over $\F_3$, with at most $2^w$ vectors for each support, the expected number of kernel vectors with support of size $w$ is at most
\[
\binom nw2^w\binom m{2w}\frac{\binom{6w}{4w}}{\binom{4n}{4w}}\le\Bigl(\frac{en}{w}\Bigr)^w2^w\Bigl(\frac{2en}{3w}\Bigr)^{2w}2^{6w}\Bigl(\frac wn\Bigr)^{4w}=\Bigl(\frac{512e^3}{9}\cdot\frac wn\Bigr)^w .
\]
Over $\F_2$ the row sum is the parity of the number of sockets of the row occupied by variables of $Y$, so each row has $0$ or $2$ such sockets and exactly $2w$ rows have two (in particular $2w\le m$); the number of such sets of row sockets is $\binom m{2w}9^w$ and the expectation is at most $\binom nw\binom m{2w}9^w/\binom{4n}{4w}\le(4e^3w/n)^w$. With $\varepsilon_3=9/(1024e^3)$ and $\varepsilon_2=1/(8e^3)$, the bound is at most $2^{-w}$ for $w\le\varepsilon_\ell n$, and, as in part (a), the sum over $1\le w\le\varepsilon_\ell n$ tends to $0$. As $e^3<20.09$, we have $\varepsilon_2>0.0062$ and $\varepsilon_3>0.000437$, and $\varepsilon_\ell n\le n/2$.

\paragraph{Part (b), large supports over $\F_2$.} Let $w=\omega n$ with $0.0062\le\omega\le\frac23$ (for $w>2n/3$ we have $2w>m$, and by the last paragraph no kernel vector with support of that size exists). The vector with support $Y$ lies in the kernel if and only if the $4w$ row sockets matched to $Y$ meet every row in an even number of sockets. The number of such sets of row sockets is the coefficient of $z^{4w}$ in $(1+3z^2)^m$, which is at most $(1+3z^2)^mz^{-4w}$ for every $z>0$. With $\binom nw\le e^{nH(\omega)}$ and $\binom{4n}{4w}\ge e^{4nH(\omega)}/(4n+1)$, the expected number of kernel vectors with support of size $w$ is at most $(4n+1)e^{n\,g_2(\omega;z)}$ for every $z>0$, where
\begin{equation}\label{eq:g2}
g_2(\omega;z)=-3H(\omega)+\tfrac43\ln(1+3z^2)-4\omega\ln z,\qquad 0.0062\le\omega\le\tfrac23 .
\end{equation}
For fixed $z$ this function is convex in $\omega$, so on an interval it is at most its larger value at the two ends. By the computation, the interval is covered by $5$ cells, each with a value of $z$ for which $g_2\le-5\cdot10^{-3}$ at both ends. So the expected number of nonzero kernel vectors with support of size at least $0.0062\,n$ is at most $(n+1)(4n+1)e^{-0.005n}\to0$, and with the small supports, the kernel over $\F_2$ is $0$ with probability tending to $1$.

\paragraph{Part (b), large supports over $\F_3$.} Let $x$ take the value $1$ on $w_1=\omega_1n$ variables and the value $2$ on $w_2=\omega_2n$ variables, with $0.000437\le\omega_1+\omega_2\le\frac23$. Label each row socket by the value of the variable occupying it; this labeling is uniformly random among the labelings with $4w_1$ labels $1$ and $4w_2$ labels $2$. $A_nx=0$ if and only if every row has label sum $0$ in $\F_3$, that is, labels $(0,0,0)$, $(1,1,1)$, $(2,2,2)$, or $0,1,2$ in one of the $6$ orders. The number of such labelings is the coefficient of $\alpha^{4w_1}\beta^{4w_2}$ in $(1+6\alpha\beta+\alpha^3+\beta^3)^m$, at most $(1+6e^{u+v}+e^{3u}+e^{3v})^me^{-4w_1u-4w_2v}$ for all real $u,v$. The number of $x$ is at most $e^{nH_3(\omega_1,\omega_2)}$ and the number of labelings is at least $e^{4nH_3(\omega_1,\omega_2)}/(4n+1)^2$, where $H_3(x,y)=-x\ln x-y\ln y-(1-x-y)\ln(1-x-y)$ (the number of sequences of a given type over three symbols and length $N$ is between $e^{NH_3}/(N+1)^2$ and $e^{NH_3}$). So the expected number of such kernel vectors is at most $(4n+1)^2e^{n\,g_3}$ for all real $u,v$, where
\begin{equation}\label{eq:g3}
g_3(\omega_1,\omega_2;u,v)=-3H_3(\omega_1,\omega_2)+\tfrac43\ln\bigl(1+6e^{u+v}+e^{3u}+e^{3v}\bigr)-4\omega_1u-4\omega_2v,
\end{equation}
on the region $\omega_1,\omega_2\ge0$, $0.000437\le\omega_1+\omega_2\le\frac23$. For fixed $(u,v)$ it is convex in $(\omega_1,\omega_2)$, so on a convex polygon it is at most its largest value at the vertices. By the computation, the region is covered by $31$ convex polygons, each with a pair $(u,v)$ for which $g_3\le-4\cdot10^{-4}$ at every vertex. So the expected number of nonzero kernel vectors with support of size between $0.000437\,n$ and $2n/3$ is at most $(n+1)^2(4n+1)^2e^{-0.0004n}\to0$; with the small supports, with probability tending to $1$ there is no nonzero kernel vector with support of size at most $2n/3$. Each row has three sockets, so $A_n\one=0$ over $\F_3$. If $x$ is in the kernel, some value $c\in\F_3$ is taken by at least $n/3$ variables, $x-c\one$ is a kernel vector with support of size at most $2n/3$, so $x=c\one$. Hence the kernel over $\F_3$ is $\spn(\one)$ with probability tending to $1$.

\section{Proof of the lemma on 2-decomposable relations}\label{app:bin}

\begin{proof}[Proof of Lemma~\ref{lem:bin}]
A map $\varphi:G\to\F_\ell$ is a homomorphism if and only if $(\varphi(t_i),\varphi(t_j))\in P^R_{ij}:=\{(y_i,y_j):y\in R^H\}$ for every $R$, every $t\in R^G$ and all $i\le j$. Each $P^R_{ij}$ is a coset of a subspace of $\F_\ell^2$: a point, a line $\{c\}\times\F_\ell$ or $\F_\ell\times\{c\}$, the whole plane, or a line $\{(x,\lambda x+c)\}$ with $\lambda\ne0$ (these are all subspaces of $\F_\ell^2$ of dimension $0$, $1$, $2$ and their cosets). Accordingly each condition is a conjunction of \emph{unary conditions} $\varphi(g)\in U$ with $U$ a point or $\F_\ell$, or it is a \emph{bijection condition} $\varphi(g')=\lambda\varphi(g)+c$ between $g=t_i$ and $g'=t_j$, where $g=g'$ is possible. (For $i=j$ the condition is unary.)

Let $\sim$ be the equivalence relation on $G$ generated by the pairs $(g,g')$ joined by a bijection condition, and let $Q$ be a class. No condition involves two different classes, so $\Hom(G,H)=\prod_Qn_Q$, where $n_Q$ is the number of maps $Q\to\F_\ell$ that satisfy the conditions on elements of $Q$. These maps form a coset in $\F_\ell^Q$ or the empty set, and each is determined by its value at one element of $Q$, because $Q$ is connected by bijection conditions; so $n_Q\in\{0,1,\ell\}$.

To define $n_Q$, let $\Delta$ be the graph on $G\times\F_\ell$ with an edge between $(g,x)$ and $(g',\lambda x+c)$ for every bijection condition $\varphi(g')=\lambda\varphi(g)+c$ and every $x$. Call $(g,x)$ \emph{good} if its connected component in $\Delta$ contains no two different pairs $(g',y),(g',y')$ with the same first entry and no pair $(g',y)$ that violates a unary condition on $g'$. If $\varphi$ satisfies the conditions on $Q\ni g$ and $\varphi(g)=x$, then the graph of $\varphi$ on $Q$ is closed under the edges of $\Delta$ and so contains the component of $(g,x)$, which is therefore good. Conversely, the component of a good $(g,x)$ meets $\{g'\}\times\F_\ell$ for every $g'\in Q$ (every bijection condition lifts to an edge from every pair), in exactly one pair, so it is the graph of a map $Q\to\F_\ell$, which satisfies all conditions on $Q$. Hence $n_Q$ is the number of $x$ with $(g,x)$ good, for each $g\in Q$. As $\ell$ is fixed, reachability in $\Delta$ is definable in fixed-point logic by $\ell^2$ formulas, one for each pair of second entries, and so are $\sim$ and, for each $c\in\{0,1,\ell\}$, the set of $g$ whose class has $n_Q=c$. Let $\zeta$ say that no class has $n_Q=0$ and let $\nu$ be the number of classes with $n_Q=\ell$.
\end{proof}

\section{Proofs of the two lemmas on codes and ternary relations}\label{app:codes}

\begin{proof}[Proof of Lemma~\ref{lem:codes}]
Induction on $r$. If $r\le2$ every word has weight at most $2$, so $C=\spn_2(C)$; hence $r\ge3$.

\emph{$r=3$.} If $\dim C=3$ then $C=F^3$ is spanned by words of weight $1$. If $\dim C=2$, each of the three subspaces $L_i=\{v\in C:v_i=0\}$ has dimension at least $1$ and consists of words of weight at most $2$, so $L_i\le\spn_2(C)$; as $\spn_2(C)\ne C$ has dimension at most $1$, we get $L_1=L_2=L_3=\spn_2(C)$, a line contained in $\{v:v_1=v_2=v_3=0\}=0$, a contradiction. If $\dim C=0$ then $C=\spn_2(C)$. So $\dim C=1$, $C=\spn(u)$, and $u$ has weight $3$ because $C\ne\spn_2(C)$; no operation is needed.

\emph{$r\ge4$.} Let $u\in C\setminus\spn_2(C)$ have the least weight $s$ among such words; $s\ge3$, and every word of $C$ of weight less than $s$ lies in $\spn_2(C)$. We show that for a suitable $i$ and operation the resulting code $C'\le F^{r-1}$ has $u|_{-i}\in C'\setminus\spn_2(C')$; the induction hypothesis then applies to $C'$.

Case $s<r$: let $i$ be a coordinate with $u_i=0$ and let $C'$ be the shortening at $i$, so $u|_{-i}\in C'$. Each word of $C'$ of weight at most $2$ is $v|_{-i}$ for a word $v\in C$ of weight at most $2$ with $v_i=0$. If $u|_{-i}\in\spn_2(C')$, then $u|_{-i}=w|_{-i}$ for a combination $w\in\spn_2(C)$ of such words, $w_i=0=u_i$, so $u=w\in\spn_2(C)$, a contradiction.

Case $s=r$: let $i=1$ and let $C'$ be the puncturing at $i$. Each word of $C'$ of weight at most $2$ is $v|_{-i}$ for a word $v\in C$ of weight at most $3<r=s$, so $v\in\spn_2(C)$. If $u|_{-i}\in\spn_2(C')$, then $u|_{-i}=w|_{-i}$ for some $w\in\spn_2(C)$, the word $u-w\in C$ has weight at most $1$ and lies in $\spn_2(C)$, so $u\in\spn_2(C)$, a contradiction.

The two cases are exhaustive because $3\le s\le r$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:ternary}]
For a nonempty coset $R'=a'+W'\subseteq\F_\ell^{r'}$ with dual code $C'$ and a coordinate $i$ we give two strict definitions over $(\F_\ell;R')$.

\emph{Shortening.} Let $R''=\{y|_{-i}:y\in R'\}$, a coset of $\{w|_{-i}:w\in W'\}$; a word $v'$ annihilates this subspace if and only if the word $v$ with $v|_{-i}=v'$, $v_i=0$ annihilates $W'$, so the dual code of $R''$ is the shortening of $C'$ at $i$. Let $e_i$ be the $i$th unit vector. If $e_i\notin W'$, each tuple of $R''$ is $y|_{-i}$ for exactly one $y\in R'$, and the atom $R'(x_1,\dots,z,\dots,x_{r'-1})$ with a witness variable $z$ at position $i$ is a strict definition of $R''$. If $e_i\in W'$, then $R'$ is invariant under changing entry $i$, and the atom with the constant $0$ at position $i$ is a strict definition of $R''$; in this case every word of $C'$ vanishes at $i$, so the shortening equals the puncturing.

\emph{Puncturing.} Fix $c$ with $y_i=c$ for some $y\in R'$ and let $R''=\{y|_{-i}:y\in R',\ y_i=c\}$, a nonempty coset of $V=\{w|_{-i}:w\in W',\ w_i=0\}$, strictly defined by the atom with the constant $c$ at position $i$. A word $v'$ annihilates $V$ if and only if some word $v$ with $v|_{-i}=v'$ annihilates $\{w\in W':w_i=0\}$, whose annihilator is $C'+\F_\ell e_i$; so the dual code of $R''$ is $\{v|_{-i}:v\in C'+\F_\ell e_i\}$, the puncturing of $C'$ at $i$.

By Lemma~\ref{lem:dec} the dual code $C$ of $R$ satisfies $C\ne\spn_2(C)$, and by Lemma~\ref{lem:codes} a sequence of shortenings and puncturings turns it into $\spn(\lambda)\le\F_\ell^3$ with $\lambda=(\lambda_1,\lambda_2,\lambda_3)$ of weight $3$. Applying the two definitions along this sequence and composing gives a strict definition over $(\F_\ell;R)$ of a nonempty coset $S\subseteq\F_\ell^3$ with dual code $\spn(\lambda)$, that is, of a coset of $\{w:\lambda_1w_1+\lambda_2w_2+\lambda_3w_3=0\}$.
\end{proof}

\section{Proof of the gadget lemma}\label{app:gadget}

\begin{proof}[Proof of Lemma~\ref{lem:gadget}]
Let $K=q(k+1)$. We describe a strategy for Duplicator in the bijective $k$-pebble game on $\Gamma(A_0),\Gamma(A_1)$. Beside it she maintains a position $\pi$ of the bijective $K$-pebble game on $A_0,A_1$ whose pebble pairs are named $(i,1),\dots,(i,q)$ for $i\le k$, plus $q$ further ones, such that:
\begin{enumerate}[(I)]
\item $\pi$ is safe, and the $q$ further pebble pairs are not on the board;
\item if pebble pair $i$ of the game on $\Gamma(A_0),\Gamma(A_1)$ lies on $(g_0,g_1)$, then either $g_0=g_1\in U$ and no $(i,\cdot)$ is on the board; or $g_0\in A_0$, $g_1\in A_1$ and $(i,1)$ lies on $(g_0,g_1)$; or $g_0=(\rho,t,z)$ and $g_1=(\rho,t',z)$ are witnesses with the same $\rho$ and $z$, and $(i,h)$ lies on $(t_h,t'_h)$ for each $h\le j$, where $j$ is the arity of $\rho$. If pebble pair $i$ is not on the board, neither is any $(i,\cdot)$.
\end{enumerate}
At the start both boards are empty, and the empty position is safe by Hella's theorem.

\emph{The invariant gives a partial isomorphism.} Since $\pi$ is a partial isomorphism, it describes an injective partial map $\pi^*$ from $A_0$ to $A_1$, and in (II) the tuple $t'$ is $\pi^*(t)$; so the pebbled pairs of the upper game form an injective partial map $\mu$. Let a tuple of $\Gamma(A_0)$ with all entries pebbled belong to a relation $R$. If it comes from an atom of $\Gamma_\emptyset$, its entries lie in $U$ and $\mu$ fixes it. Otherwise it comes from an atom $\beta\in\Gamma_\rho$ and a tuple $t\in\rho^{A_0}$. We find $t'\in\rho^{A_1}$ such that $\pi\cup\{t_h\mapsto t'_h\}$ is a partial isomorphism: if an entry is a witness over $t$, then $t'=\pi^*(t)$ is on the board, and $t'\in\rho^{A_1}$ since $\pi$ preserves $\rho$; if not, Spoiler may put the $q$ further pebble pairs on $t_1,\dots,t_j$ in turn against Duplicator's strategy from the safe position $\pi$, and the answers $t'_1,\dots,t'_j$ give a safe position, which is a partial isomorphism. In both cases every entry of the tuple that is an element $t_h$ of $A_0$ is mapped by $\mu$ to $t'_h$, every witness $(\rho,t,z)$ to $(\rho,t',z)$, and elements of $U$ to themselves, so the image is the tuple that $\beta$ and $t'$ contribute to $R$ in $\Gamma(A_1)$. The same argument with the two structures exchanged (Spoiler may choose the element of $A_1$, since Duplicator's answers are bijections) shows that $\mu^{-1}$ preserves relations.

\emph{A move.} Spoiler chooses pebble pair $i$. Remove the pairs $(i,\cdot)$ from $\pi$; the position stays safe (Duplicator keeps playing her strategy for the larger position, so every position reached is contained in one reached by that strategy, and a subposition of a partial isomorphism is a partial isomorphism) and has at most $q(k-1)$ pebble pairs on the board. Duplicator defines bijections $\gamma_j:A_0^j\to A_1^j$ for $j\le q$ by letting Spoiler, in the lower game, place $(i,1),\dots,(i,j)$ in turn: $\gamma_j(t)=(f(t_1),f_{t_1}(t_2),\dots,f_{t_1\dots t_{j-1}}(t_j))$, where $f$ is her answer at the current position and $f_{t_1\dots t_h}$ her answer after $(i,1),\dots,(i,h)$ were placed on $t_1,\dots,t_h$ and their images. Each $\gamma_j$ is a bijection, being built from bijections coordinate by coordinate, and the position reached for $t$ is safe; so $t\in\rho^{A_0}$ if and only if $\gamma_j(t)\in\rho^{A_1}$ for $\rho$ of arity $j$. Her answer in the upper game is $F(g)=f(g)$ for $g\in A_0$, $F(u)=u$ for $u\in U$ and $F(\rho,t,z)=(\rho,\gamma_j(t),z)$, a bijection from $\Gamma(A_0)$ to $\Gamma(A_1)$. It respects the other pebble pairs: for elements of $A_0$ and tuples $t$ whose entries are on the board of $\pi$, the answers $f,f_{t_1},\dots$ must respect the pairs of $\pi$, so $\gamma_j(t)=\pi^*(t)$. When Spoiler puts pebble pair $i$ on $g$ and $F(g)$, she updates $\pi$: nothing for $g\in U$; $(i,1)$ on $(g,f(g))$ for $g\in A_0$; $(i,1),\dots,(i,j)$ on $t$ and $\gamma_j(t)$ for a witness over $t$. The new $\pi$ is safe and uses no further pebble pair, so (I) and (II) hold again.
\end{proof}

\section{Proofs of the game lemma and the consistency lemma}\label{app:game}

\begin{proof}[Proof of Lemma~\ref{lem:enc}]
Write $B=\Enc(A,b,D)$, $B'=\Enc(A,b',D)$. For $s:P\to\Z_\ell$ let $f_s(x_{v,i})=x_{v,i+s(v)}$ for $v\in P$. Duplicator keeps the invariant: there is $s\in\mathcal F$ whose domain is the set of $v$ such that some $x_{v,i}$ is pebbled in $B$, and every pebble pair lies on some $(g,f_s(g))$.

\emph{Such a position is a partial isomorphism.} The map $f_s$ is injective. By Definition~\ref{def:enc}, a tuple of pebbled elements lies in a relation $R^j_a$ of $B$ exactly if it has a \emph{source} of index $a$: a row source $(e;i,j,h)$, the tuple being $(x_{e_1,i},x_{e_2,j},x_{e_3,h})$, of index $b_e+i+j+h$; a link source $(v;i,j)$, of index $i+j$ for $\ell=2$ and $j-i$ for $\ell=3$; or a pin source $(v;i)$, $v\in D$, of index $i$; the same holds in $B'$ with $b'$. The map $f_s$ sends the tuple of the row source $(e;i,j,h)$ to that of $(e;i+s(e_1),j+s(e_2),h+s(e_3))$, whose index in $B'$ is $b'_e+i+j+h+(As)_e=b_e+i+j+h$ by (i). It sends the tuple of the link source $(v;i,j)$ to that of $(v;i+s(v),j+s(v))$, of the same index (for $\ell=2$ because $2s(v)=0$), and the tuple of the pin source $(v;i)$ to that of $(v;i+s(v))=(v;i)$ by (i). So $f_s$ maps every source in $B$ to a source in $B'$ of the same index, and $f_s^{-1}=f_{-s}$ maps every source in $B'$ to a source in $B$ of the same index by the same computation. Hence a tuple of pebbled elements lies in $R^j_a$ in $B$ if and only if its image does in $B'$.

\emph{A move.} The empty position satisfies the invariant with the empty map, which lies in $\mathcal F$. Let Spoiler choose pebble pair $i$, let $P''$ be the set of $v$ with a pebble other than $i$ on some $x_{v,\cdot}$, and $s''=s|_{P''}\in\mathcal F$; $|P''|\le k-1$. For $v\in P''$ put $\tau_v=s''(v)$; for $v\notin P''$ let $s_v\in\mathcal F$ extend $s''$ and be defined at $v$, by (ii), and put $\tau_v=s_v(v)$. Duplicator answers with the bijection $x_{v,j}\mapsto x_{v,j+\tau_v}$, which agrees with $f_{s''}$ on the other pebbles. If Spoiler puts the pebble on $x_{v,j}$, the invariant holds with $s''$ if $v\in P''$ and with $s_v|_{P''\cup\{v\}}\in\mathcal F$ otherwise.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:cons}]
(1) \emph{$\partial(S\cup S')\subseteq\partial S\cup\partial S'$ for $S,S'\subseteq M$}: a variable occupying exactly one socket of the rows in $S\cup S'$ has that socket in a row of $S$ or of $S'$ and occupies exactly one socket there.

(2) \emph{If $|J|\le\gamma r/2$, then $\Cl(J)$ is $J$-sealed and $|\Cl(J)|\le|J|/\gamma$.} Let $S_1,\dots,S_N$ be the nonempty $J$-sealed sets (if there are none, $\Cl(J)=\emptyset$) and $T_j=S_1\cup\dots\cup S_j$; by (1), $\partial T_j\subseteq J$. We show $|T_j|\le|J|/\gamma$ by induction. $|S_1|\le r$, so $\gamma|S_1|\le|\partial S_1|\le|J|$. If $|T_j|\le|J|/\gamma\le r/2$, then $|T_{j+1}|\le|T_j|+|S_{j+1}|\le r$, so expansion applies to $T_{j+1}$ and $\gamma|T_{j+1}|\le|\partial T_{j+1}|\le|J|$. Hence $|\Cl(J)|\le|J|/\gamma\le r/2$.

(3) \emph{If $J\subseteq J'$ then $\Cl(J)\subseteq\Cl(J')$}, since $J$-sealed sets are $J'$-sealed.

\emph{$\mathcal F$ is nonempty and closed under restrictions.} The empty map lies in $\mathcal F$ by the hypothesis on $\tau_0$. If $s\in\mathcal F$ with domain $P$ and witness $\tau$, and $P'\subseteq P$, then $\tau$ witnesses $s|_{P'}\in\mathcal F$ by (3).

\emph{Condition (i).} Let $s\in\mathcal F$ with domain $P$ and witness $\tau$. If $e_1,e_2,e_3\in P$, then $\{e\}$ is $(P\cup D)$-sealed, as $1\le r/2$ and $\partial\{e\}\subseteq P$; so $e\in\Cl(P\cup D)$ and $(As)_e=(A\tau)_e=d_e$. And $s=\tau=0$ on $P\cap D$.

\emph{Condition (ii).} Let $s\in\mathcal F$ with domain $P$, $|P|<k$, witness $\tau$, and $v\in X$. Put $J=P\cup D$ and $J'=J\cup\{v\}$, so $|J'|\le k+|D|\le\gamma r/2$. It suffices to find $\tau':X\to\Z_\ell$ that agrees with $\tau$ on $J$ and satisfies $(A\tau')_e=d_e$ for all $e\in\Cl(J')$; then $s'=\tau'|_{P\cup\{v\}}$ lies in $\mathcal F$ with witness $\tau'$. Let $X_0$ be the union of $J$ and the set of variables occurring in rows of $\Cl(J)$, and $T=\Cl(J')\setminus\Cl(J)$.

\emph{Claim: for every nonempty $T'\subseteq T$ some variable outside $X_0$ occupies exactly one socket of the rows in $T'$.} If not, $\partial T'\subseteq X_0$. Let $V=\Cl(J)\cup T'\subseteq\Cl(J')$, so $|V|\le r/2$ by (2). Let $w\in\partial V$. The rows of $T'$ are not in $\Cl(J)$. If the socket of $w$ is in a row of $T'$, then $w\in\partial T'\subseteq X_0$ and $w$ occurs in no row of $\Cl(J)$, so $w\in J$. If its socket is in a row of $\Cl(J)$, then $w\in\partial\Cl(J)\subseteq J$ by (2). So $V$ is $J$-sealed, $T'\subseteq\Cl(J)$, and $T'$ is empty, a contradiction.

By the claim, applied repeatedly, the rows of $T$ can be listed as $e^1,\dots,e^L$ with variables $u_1,\dots,u_L\notin X_0$ such that $u_i$ occupies exactly one socket of the rows $e^i,\dots,e^L$, and this socket is in $e^i$. Then $u_i$ does not occur in $e^{i'}$ for $i'>i$, and so the $u_i$ are pairwise different. Let $\tau'=\tau$ outside $\{u_1,\dots,u_L\}$, and define $\tau'(u_L),\tau'(u_{L-1}),\dots,\tau'(u_1)$ in this order so that $(A\tau')_{e^i}=d_{e^i}$: when $\tau'(u_i)$ is defined, the other variables of $e^i$ already have values, $u_i$ has coefficient $1$ in row $e^i$, and the values defined later belong to variables that do not occur in $e^i$. Rows of $\Cl(J)$ contain only variables of $X_0$, where $\tau'=\tau$, so they stay satisfied; and $\Cl(J')=\Cl(J)\cup T$ by (3).
\end{proof}

\end{document}